\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,needspace}
\usepackage[margin=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164A65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Etsuo Kato},pdftitle={Minimal base profiles and evaluation subspaces of regular Mahler values},
 pdfkeywords={Mahler systems, algebraic independence, purity, evaluation subspaces}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-2em}\Large\bfseries Minimal base profiles and evaluation subspaces\\of regular Mahler values}
\author{Etsuo Kato\\[-1pt]\small\href{mailto:etsuokato.r@gmail.com}{\texttt{etsuokato.r@gmail.com}}}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For each multiplicative dependence class of integer bases, prescribe an upper bound on the number of variables in each linear Mahler system. We prove that the resulting algebraically closed fields of regular values preserve arbitrary intersections and algebraically closed composita of these bounds. Every element of the ambient field $\Omega$ has a unique finite least profile, and every finite profile is realized by some real number. We recover the prescribed base after rank compression by applying the Skolem--Mahler--Lech theorem. For each base class and each subspace arising from a contracting evaluation tuple modulo torsion, we construct infinitely many products algebraically independent over the field generated by regular values from all other classes and from all same-class systems whose spaces fail to contain the given subspace. Competing spaces may have arbitrarily large dimension and may intersect the given space nontrivially. This gives an order embedding for downsets. The intersection formula holds on the field of explicit products for arbitrary downsets. It holds in the ambient field for downsets of lines and for unions of principal downsets from a fixed family whose spaces form a direct sum within each base class.
\end{abstract}
{\small\noindent\textbf{MSC 2020.} 11J81, 11J91.\par
\par}

\section{Fields and profiles}\label{sec:1}

A representation by regular Mahler values may involve many different integer bases. Can the least variable bounds for the individual bases be attained simultaneously? For example, can a loss of one variable at base 2 be compensated by unlimited access to bases 3 and 6? To pose this question we group bases which have a common positive power.

For a more refined question consider
\[
 \prod_{n\ge0}\left(1-\frac{2^{-2^n}+3^{-2^n}}{5}\right).
\]
Can regular values at arguments generated by $2,5,7$ modulo roots and torsion produce this number, even up to algebraicity? Their space shares the direction of $2$ with the input plane and has larger dimension. Theorem~\ref{res:6}, with base $2$ and ordered inputs $(1/2,1/3)$ for this plane, excludes such a representation even if we also allow all one-variable systems and every other base class.

Put $K=\overline{\mathbb Q}\subset\mathbb C$ and write $\operatorname{acl}(S)$ for the set of complex numbers algebraic over $K(S)$. Throughout, the join of fields means $\operatorname{acl}$ applied to their union. Write $[q]z=(z_1^q,\ldots,z_r^q)$ for an integer $q\ge2$. We use the convention of \cite[Definition 1.1]{Kato}. A system is
\[
 F(z)=A(z)F([q]z),\qquad
 F\in K\{z\}^m,\quad A\in\operatorname{GL}_m(K(z)).
\]
The braces denote convergent germs at zero. An algebraic tuple $\alpha$ with $0<|\alpha_i|<1$ is regular if the entries of both $A$ and $A^{-1}$ are regular at $[q^n]\alpha$ for all $n\ge0$. The value is obtained by iterating into the convergence domain and transporting the vector back. Each forward shift changes the vector by an invertible matrix over $K$.

Let $\mathcal M_{q,d}$ be $\operatorname{acl}$ of all coordinates of such values with $1\le r\le d$, with no bound on $m$ or on the number of systems. Set $\mathcal M_{q,0}=K$. The \textbf{rank} of a tuple is the rank of the multiplicative group generated by its coordinates.

\Needspace{4\baselineskip}
\begin{theorem}[fixed base]\label{res:1}
For every $b\ge1$ and finite $d\ge0$,
\[
 \mathcal M_{q^b,d}=\mathcal M_{q,d}.
\]
In either field, the bound on variables can be replaced by the same bound on the rank of each evaluation tuple. In fact the two changes preserve the generated fields even before algebraic closure.
\end{theorem}

Before algebraic closure the two fields are generated over $K$ by all regular value coordinates subject to the variable bound and the rank bound, respectively. Write
\[
 V=K^\times\otimes_{\mathbb Z}\mathbb Q,\qquad
 L(\alpha)=\operatorname{span}_{\mathbb Q}\{[\alpha_i]_{\mathrm m}\}\subset V,
\]
where $[u]_{\mathrm m}$ denotes the class of $u$ in additive notation. This evaluation space has dimension equal to the rank. Write $\nu([u]_{\mathrm m})=-\log|u|$, extended by rational linearity.

Let $\Lambda$ be the quotient of the integer bases by $q\sim r$ if $q^a=r^b$ for some positive integers $a,b$. By Theorem~\ref{res:1} we can put $E_{\lambda,d}=\mathcal M_{q,d}$ for any representative $q$ of $\lambda$. Put $E_{\lambda,\infty}=\bigcup_{d<\infty} E_{\lambda,d}$, already algebraically closed by nesting. A profile is a function $f:\Lambda\to\mathbb N_0\cup\{\infty\}$. Define
\[
 E(f)=\operatorname{acl}\left(\bigcup_{\lambda\in\Lambda}E_{\lambda,f(\lambda)}\right),
 \qquad \Omega=E(f_\infty).
\]
Here $f_\infty(\lambda)=\infty$ for every $\lambda$. We call a profile finite if its support is finite and every entry is finite.

\Needspace{4\baselineskip}
\begin{theorem}[least profiles]\label{res:2}
For any nonempty family of profiles,
\[
 \bigcap_i E(f_i)=E(\inf_i f_i),\qquad
 \operatorname{acl}\left(\bigcup_i E(f_i)\right)=E(\sup_i f_i).
\]
The operations on profiles are pointwise. We have $E(f)\subseteq E(g)$ exactly when $f\le g$. If $f\not\le g$, then
\[
 \operatorname{trdeg}_{E(g)} E(f\vee g)=\aleph_0.
\]
Every $x\in\Omega$ has a unique least profile $p_x$, finite, with $x\in E(f)$ exactly when $p_x\le f$. Every finite profile occurs for a real $x$.
\end{theorem}

In particular the variable dimension of \cite{Kato} is $\max_\lambda p_x(\lambda)$ on $\Omega$. Section~\ref{sec:4} strengthens the lower bound by distinguishing different evaluation spaces of equal rank. Section~\ref{sec:5} specifies where an intersection theorem survives this refinement.

\subsection*{Relation to previous work}

Adamczewski and Faverjon \cite[Theorem 2.8 and Corollary 2.9 in the preprint]{AF} prove purity and additivity for independent transformations. Theorems 2.1 and 2.2 of \cite{AFlinear} record the precise specializations for scalar power maps used here.

For a base $q$ and a nonzero algebraic point $\alpha$ in the open unit disk, the algebra $\mathbf M_{K,q,\alpha}$ of \cite{AFlinear} consists of values at $\alpha$ of one-variable $q$-Mahler power series over $K$ defined there. Theorem A.1 of \cite{AFadd} treats transcendental values at pairwise multiplicatively independent points. Theorem 1.1 of \cite{AFlinear} classifies the algebras and gives linear disjointness across inequivalent pairs. Once independence within each witness family is known, this covers separation among lines. Proposition~\ref{res:9} derives a full intersection identity for lines using only containment in these algebras before taking algebraic closure.

The strict dimension jumps and the divisor criterion come from \cite{Kato}. Section~\ref{sec:2} resolves the intermediate regularity issue left after \cite[Proposition 4.4]{Kato}. The remaining profile argument uses purity and field theory. For real inputs in $(0,1)$ and positive coefficients, \cite[Theorem 1.2]{Kato} already separates products from systems of smaller dimension. Our negative coefficients require the divisor argument itself. Given independence of the products over $K$, purity handles competitors in other classes \cite[Theorem 2.8]{AF} and same-class competitors whose \textbf{combined} span meets the input space trivially \cite[Theorem 2.6 and Corollary 2.9]{AF}. Proposition~\ref{res:10} gives a field intersection formula in the direct-sum case. Theorem~\ref{res:6} tests containment separately for each competitor. It applies even when the competing spaces together span the input space, or when individual spaces of equal or larger dimension meet it in a proper nonzero subspace.

Brechler \cite[Theorem 1.2]{Brechler} lifts homogeneous relations at regular admissible points of a multivariate system to functional relations with polynomial coefficients. Equations mixing several substitutions within one equation, as in \cite{Merino}, are outside our definition.

\section{Returning to the prescribed base}\label{sec:2}

\Needspace{4\baselineskip}
\begin{lemma}[compression preserving the evaluation space]\label{res:3}
Let $F(z)=A(z)F([q^b]z)$ be a system in $n$ variables with $F\in K\{z_1,\ldots,z_n\}^m$, regular at $\alpha$ of rank $h$. There exist a positive multiple $a$ of $b$, a system
\[
 H(z)=B(z)H([Q]z),\qquad Q=q^a,
\]
in $h$ variables and an independent contracting algebraic tuple $\beta$ regular for it, with $L(\beta)=L(\alpha)$ and $F(\alpha)=R H(\beta)$ for some $R\in\operatorname{GL}_m(K)$.
\end{lemma}

\begin{proof}
We give the rank argument from the proof of \cite[Proposition 4.4]{Kato} to track the space explicitly (see also \cite[Lemma 4.2]{Kato} and \cite[Lemma A.3]{AFadd}). Write $v_i=[\alpha_i]_{\mathrm m}$, $L=L(\alpha)$. Choose a rational basis $\theta_1,\ldots,\theta_h$ of $L^*$ with $\theta_j(v_i)>0$ for all $i,j$ and $\nu|_L=\sum_j c_j\theta_j$ with all $c_j>0$. Indeed, in the real affine slice $\theta(v_1)=1$ the normalized functional is interior to the region defined by the strict inequalities. Enclose it in a small simplex there and perturb the vertices to rational points, retaining interiority. The vertices are linearly independent by the slice equation. For $h=1$ use the unique point of the slice.

Let $w_j$ be the dual basis and choose $M>0$ integral clearing all denominators of the $\theta_j(v_i)$. Take $\beta_j\in K^\times$ representing $w_j/M$, possible since every algebraic number has roots in $K$. Then $-\log|\beta_j|=c_j/M>0$ and the coordinate classes form a basis of $L$. Hence $\beta$ is multiplicatively independent and
\[
 \alpha_i=\zeta_i\beta^{u_i},\qquad u_{ij}=M\theta_j(v_i)\in\mathbb Z_{>0},
\]
where each $\zeta_i$ is a root of unity because the kernel of the class map is torsion.

Put $r=q^b$. Shift $\alpha$ by $[r^s]$ until all $\eta_i=\zeta_i^{r^s}$ have orders prime to $r$. Choose $k\ge1$ with $Q=r^k$ fixing all twists under powering, so $a=bk$. Then $\phi_i(z)=\eta_i z^{r^s u_i}$ gives $\phi(\beta)=[r^s]\alpha$ and $\phi\circ[Q]=[Q]\circ\phi$. Take $H=F\circ\phi$ and substitute $\phi$ into the ordered $k$-step matrix product to obtain $B$. The factor indexed by $0\le j<k$ at $[Q^t]\beta$ is $A([r^{s+kt+j}]\alpha)$, so it and its inverse are regular. The positive exponents ensure convergence of the substituted germ near zero. In particular the substitutions are defined as rational functions, even if $\phi$ is not dominant. The first $s$ original matrices evaluated along the orbit give $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{res:1}]
Iterating a base-$q$ system $b$ times preserves regularity on the sparser $[q^b]$-orbit. Conversely apply Lemma~\ref{res:3} to a base-$q^b$ system.

Take a nonzero polynomial $\Delta$ clearing all denominators of $B$ and $B^{-1}$. Writing only nonzero terms, we have
\[
 \Delta([\ell]\beta)=\sum_v d_v(\beta^v)^\ell,\qquad \ell\ge1.
\]
Distinct characteristic roots have no root-of-unity quotient by independence. The sequence is nonzero by Vandermonde and has only finitely many zeros by the nondegenerate Skolem--Mahler--Lech theorem \cite{Bilu}. Thus for sufficiently large $N$, $\gamma=[Q^N]\beta$ has $\Delta([q^n]\gamma)\ne0$ for every $n\ge0$. The shift to $\gamma$ is along the original regular $Q$-orbit.

Alternatively \cite[Theorem 2.2]{NTT} gives finiteness of the exceptional $q$-iterates directly. The matrix $qI_h$ has no root-of-unity eigenvalue and no nonzero character becomes trivial along a subsequence, by multiplicative independence. Comparing absolute values alone would miss possible ties between distinct monomials.

Set $G_i(z)=H([q^i]z)$ for $0\le i<a$. Then
\[
 G_0(z)=B(z)G_{a-1}([q]z),\qquad
 G_i(z)=G_{i-1}([q]z)\quad(1\le i<a).
\]
Since $\Delta([q^n]\gamma)\ne0$, both $B$ and $B^{-1}$ are regular there. The block permutation matrix with one weighted block and its inverse are regular throughout the $q$-orbit of $\gamma$. Since $L(\gamma)=L(\beta)$, the cyclic construction preserves the evaluation space. The first block suffices to recover the original values over $K$. Since $h$ is at most the original number of variables, this proves the reverse inclusion. Taking $b=1$ also proves rank compression at the original base. Rank zero allows no nonempty contracting tuple.
\end{proof}

\paragraph{Why independence matters.} For $q=2$, $0<t<1$ algebraic and $\zeta$ a primitive cube root of unity, $z_2-\zeta^2z_1$ is nonzero on the $[4]$-orbit of $(t,\zeta t)$ and vanishes at every intervening odd iterate of $[2]$. A shift along the sparser $[4]$-orbit alone cannot justify the argument.

\section{Proof of the profile theorem}\label{sec:3}

\Needspace{4\baselineskip}
\begin{lemma}[combining classes]\label{res:4}
For each $\lambda$, choose any algebraically independent set $T_\lambda$ over $K$ in $E_{\lambda,\infty}$. Their indexed union is algebraically independent over $K$.
\end{lemma}

\begin{proof}
Select finitely many elements in finitely many classes. In each class choose finitely many full value vectors over which the selected elements are algebraic. Within each class iterate to a common base, take a direct sum in separate variables and apply Lemma~\ref{res:3}. Advance into a convergence domain. These operations preserve regularity and recover the full vectors by invertible matrices over $K$. The resulting powers are pairwise multiplicatively independent across classes, since any common power would identify two classes. Within each class the point has globally multiplicatively independent nonzero algebraic coordinates in the open unit disk. Thus \cite[Theorem 2.2]{AFlinear} gives additivity of transcendence degrees of the full vectors. Adjoining the selected elements to their respective fields does not affect any of these degrees, including the joint one. Extend each selection to a transcendence basis of its enlarged finite-type field. The combined list spans up to algebraicity and has length equal to the joint transcendence degree. It is independent.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[finite support]\label{res:5}
Let $T$ be algebraically independent over $K$. Each $x\in \operatorname{acl}(T)$ has a finite support $S_x\subseteq T$ such that for all $U\subseteq T$,
\[
 x\in \operatorname{acl}(U)\quad\Longleftrightarrow\quad S_x\subseteq U.
\]\end{lemma}

\begin{proof}
On $K(T)$ take the partial derivatives $\partial_t$ for $t\in T$. They extend uniquely to $\operatorname{acl}(T)$ in characteristic zero. Indeed for a minimal polynomial $P$ of an algebraic element $y$ the forced value is $-(\partial_t P)(y)/P'(y)$, differentiating coefficients in the numerator. The quotient rule on the simple extension gives existence, and uniqueness gives compatibility on finite extensions. Put $S_x=\{t:\partial_t x\ne0\}$. Algebraicity over a finite subset gives finiteness and the forward implication. Conversely, if all derivatives outside $U$ kill $x$, apply each to the monic minimal polynomial of $x$ over $K(T)$ evaluated at $x$. The differentiated polynomial has smaller degree, so every coefficient derivative vanishes. A rational function uses finitely many variables and in characteristic zero a vanishing derivative in one variable makes it independent of that variable, by reducing a fraction to coprime terms. Thus the coefficients lie in $K(U)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{res:2}]
Successively extend transcendence bases along each chain $E_{\lambda,d}$, starting from the empty basis. Denote the new elements at step $j$ by $T_{\lambda,j}$. Each increment is countably infinite by \cite[Corollary 1.3 and Lemma 5.1]{Kato}. The union along each chain is a basis at infinity. By Lemma~\ref{res:4} the overall union $T$ is independent. We obtain
\[
 E(f)=\operatorname{acl}(T_f),\qquad T_f=\bigcup_{\lambda,\ 1\le j\le f(\lambda)}T_{\lambda,j}.
\]
Intersections follow from Lemma~\ref{res:5}. Joins follow from unions, since a supremum of integer bounds reaching a finite threshold requires some bound to reach it. An omitted increment stays independent over $E(g)$ by independence and invariance of transcendence degree under algebraic extension. Countability gives the matching upper bound.

For $x\in\Omega$, take in each class the largest level met by $S_x$, using zero for an empty set. This gives $p_x$ and proves its independence of all basis choices by minimality. For a prescribed finite profile choose one real element of exact level in each active class. At level $d\ge2$ use
\[
 \prod_{n\ge0}\left(1+\sum_{i=1}^d \ell_i^{-q^n}\right)
\]
with distinct primes $\ell_i$ by \cite[Theorem 1.2]{Kato}. At level one use $\prod_{n\ge0}(1-2^{-1-q^n})$ by the proof of \cite[Corollary 1.3]{Kato}. Include each chosen element in its increment basis, possible by transcendence over the preceding algebraically closed field. Their sum has precisely these elements as derivative support. The empty sum is zero.
\end{proof}

\paragraph{Example.} Add the displayed products at $(q,d)=(2,2)$ and $(3,3)$ using the first $d$ primes. Bases 4 and 9 give the same bounds. Reducing the first bound to one fails even with unrestricted access to all other classes, including that of 6. The triple $2,3,6$ illustrates why pairwise independence is the appropriate hypothesis.

\section{Separating evaluation subspaces}\label{sec:4}

Use the evaluation spaces and functional of Section~\ref{sec:1}. The possible spaces are precisely the nonzero finite-dimensional rational subspaces $L$ with $\nu|_L\ne0$. Indeed one can choose a basis with strictly positive $\nu$ by changing the sign of one nonzero direction as needed and adding multiples of it to the remaining vectors. Every vector is represented by an algebraic number since roots exist in $K$, and the kernel of the class map is the torsion subgroup. Denote this countable poset of spaces by $\mathcal L$.

Order the pairs $\mathfrak a=(\lambda,L)$ by containment of spaces within the same class only. For a downward closed subset (a \textbf{downset}) $I$ of this poset, let $F(I)$ be $\operatorname{acl}$ of all regular value coordinates with pair in $I$. Theorem~\ref{res:1} and its construction preserve the evaluation space, since the independent parameters span the original space, shifts rescale by a nonzero integer and the cyclic construction keeps the point. Thus one may fix one representative per class. In particular
\[
 F(I_f)=E(f),\qquad I_f=\{(\lambda,L):\dim L\le f(\lambda)\}.
\]

For every pair choose once and for all a representative base $q$ of its class and a contracting independent tuple $\alpha$ representing a basis of $L$. For each rational prime $p>\dim L$ set
\[
 w_{\mathfrak a,p}=\prod_{n\ge0}\left(1-\frac{1}{p}\sum_{i=1}^{d}\alpha_i^{q^n}\right),
 \qquad d=\dim L.
\]
These products converge to nonzero values since the absolute perturbations are summable and each is less than one. They are regular scalar values, with algebraic Taylor coefficients by degree growth. Write $W_{\mathfrak a}$ for this indexed family and $W_I$ for the union over $\mathfrak a\in I$. Write $W$ for all witnesses.

\Needspace{4\baselineskip}
\begin{theorem}[subspace separation]\label{res:6}
(a) For every downward closed $I$, the witnesses indexed by pairs outside $I$ are jointly algebraically independent over $F(I)$.

(b) For $\mathfrak a=(\lambda,L)$, the family $W_{\mathfrak a}$ is algebraically independent over the algebraically closed field generated by all other base classes and all same-class systems whose evaluation spaces do not contain $L$, regardless of their dimensions.
\end{theorem}

The proof needs the directions of the Newton polytopes, including the case of a binomial in one direction. We give the details since the dimension estimate by itself would allow a larger competing space to obscure a missing direction.

\subsection{Directions of divisors}\label{sec:4.1}

On an $r$-torus over $K$, let $U(D)$ be the rational span of differences of exponents in an irreducible Laurent equation for a prime divisor $D$. Units have no effect. If a nonzero rational function belongs to the field generated by monomials with exponents in a subspace $\mathcal H$, every prime of its divisor satisfies $U(D)\subseteq \mathcal H$. Indeed express the function as a quotient of Laurent polynomials supported in $\mathcal H$. Newton polytopes add under multiplication, since extremal weight forms multiply without cancellation. Every direction of a summand is a direction in the span of differences of the sum, by fixing a point of the other summand.

For $\tau=[Q]$ one has $U(\tau D)=U(D)$. The preimage of $\tau D$ is the union of translates of $D$ by the finite kernel of $\tau$. Pullback scales the Newton polytope by $Q$, whereas the factors have the same direction space as $D$. This also proves invariance for each inverse-image component, since a finite map preserves dimension. These are the subspace versions of \cite[Lemma 2.1]{Kato}.

\subsection{A single omitted space}\label{sec:4.2}

\paragraph{Divisor criterion} (\cite[Theorem 3.1]{Kato}). Put $k=K(z)$ and $\sigma f=f\circ \tau$. Suppose nonzero germs $f_i=P_i\sigma f_i$ with $P_i\in k^\times$ are given together with $Y=A\sigma Y$, $A\in\operatorname{GL}_m(k)$. For each $i$ assume there is a chain of distinct prime divisors $(D_n)_{n\in\mathbb Z}$ with $\tau D_n=D_{n+1}$ such that for every $n$ and every $j$,
\[
 A\in\operatorname{GL}_m(\mathcal O_{D_n}),\qquad
 \operatorname{ord}_{D_n}P_j=\delta_{n0}\delta_{ij},
\]
where $\mathcal O_{D_n}$ is the local ring at the generic point. Then the $f_i$ are algebraically independent over $k(Y)$.

\begin{proof}[Proof of Theorem~\ref{res:6}(b)]
Fix $\mathfrak a=(\lambda,L)$ and finitely many primes for $W_{\mathfrak a}$. Take finitely many competing regular systems as in Theorem~\ref{res:6}(b). Within $\lambda$, iterate all systems to a common power of their bases. Use one block on the shared input tuple for all the scalar witnesses and separate variables for each competitor. Apply Lemma~\ref{res:3} to this direct sum. Its monomial substitution restricts on each block to the monomials for that block's own inputs, and the witness shifts and twists are identical for all primes. Write $\beta$ for the resulting independent tuple and $Q=q^b$ for the common power. In the rational exponent space, $u\mapsto\sum_i u_i[\beta_i]_{\mathrm m}$ is injective. Under this map the span $\mathcal H$ of the witness exponents $a_1,\ldots,a_d$ identifies with $L$, since twists are torsion and shifts multiply all classes by a nonzero integer. The monomial spans for competitor matrices and inverses map into the respective competitor spaces. None contains $\mathcal H$.

Substitution into the scalar equation and multiplication of its first $b$ factors give the coefficients (also when $d=1$)
\[
 P_p=\prod_{j=0}^{b-1}\left(1-p^{-1}
       \sum_{i=1}^d\eta_i^{q^j}z^{q^j a_i}\right),
\]
where the $\eta_i$ are roots of unity independent of $p$. For $d\ge2$, \cite[Lemma 2.3]{Kato} with $c=-1/p$ gives a two-sided chain of distinct primes $D_n$ for each $p$, with $\tau(D_n)=D_{n+1}$ and
\[
 \operatorname{ord}_{D_n}P_{p'}=\delta_{n0}\delta_{pp'}.
\]
The initial divisor has direction $\mathcal H$ by its support and irreducibility, hence all do.

For $d=1$, write $a_1=e u$ with $u$ primitive and $e\ge1$. In the character $y=z^u$, choose $\rho_0^e=p/\eta_1$, set $\rho_{n+1}=\rho_n^Q$ forwards and choose successive $Q$-th roots backwards. The primes $D_n=V(y-\rho_n)$ are irreducible since a primitive character extends to a lattice basis. Their images are as asserted by surjectivity on the other torus coordinates. They are distinct since $|\rho_n|=p^{Q^n/e}$. A zero of the $j$-th factor for $p'$ would imply
\[
 p^{q^{bn+j}}=p'.
\]
Clearing a possible denominator in the exponent and using prime factorization gives $p=p'$ and $bn+j=0$, hence $n=j=0$. This zero is simple. Again $U(D_n)=\mathcal H$.

The direction calculation shows that no entry of a competing matrix or its inverse has a pole along these chains. For the direct sum $A$ of the competing matrices this gives $A\in\operatorname{GL}_m(\mathcal O_{D_n})$ at every prime of every chosen chain. By \cite[Theorem 3.1]{Kato}, the witness germs are algebraically independent over the rational function field with all competing solution coordinates adjoined. The system is regular at the common independent tuple. Apply \cite[Lemma 4.1]{Kato} to transfer this independence to values, or apply \cite[Theorem 2.1]{AFlinear} to the full system and the competitor subsystem and subtract the transcendence degrees after advancing into convergence domains. Empty competitors may be replaced by the constant system. Inverting the changes over $K$ recovers the claim within $\lambda$.

For competitors in other classes apply additivity as in Lemma~\ref{res:4}, with and without the witnesses. The increase is unchanged. Finite character of algebraic dependence and invariance under algebraic extension give the single-space assertion over the entire specified field.
\end{proof}

\subsection{Joint independence}\label{sec:4.3}

\begin{proof}[Proof of Theorem~\ref{res:6}(a)]
Take a finite list of distinct indexed witnesses outside $I$. Choose a maximal pair among its labels. No other distinct label in the list lies above it, and no label in $I$ can lie above it by downward closure. Thus the group with this maximal label is independent over the field generated by $F(I)$ and all remaining witnesses in the list, by Section~\ref{sec:4.2}. Induct on the number of labels, adding the maximal group last. This proves (a).
\end{proof}

\paragraph{Example.} In one base take $L$ spanned by the classes of 2 and 3. A witness with inputs $1/2,1/3$ and $p=5$ is transcendental even over all regular systems supported on the span of 2, 5 and 7 together with all one-variable systems and all other base classes. Allowing the two lines of 2 and 3 separately does not allow their plane.

\Needspace{9\baselineskip}
\section{Consequences and limits}\label{sec:5}

\Needspace{4\baselineskip}
\begin{corollary}[order embedding and trace]\label{res:7}
The assignment $I\mapsto F(I)$ preserves arbitrary joins and reflects inclusion. If $I\not\subseteq J$, then $F(I\cup J)$ has countably infinite transcendence degree over $F(J)$. Moreover,
\[
 F(I)\cap \operatorname{acl}(W)=\operatorname{acl}(W_I),\qquad
 \operatorname{acl}(W)\cap\bigcap_i F(I_i)=\operatorname{acl}(W_{\bigcap_i I_i})
\]
for every nonempty family of downsets.
\end{corollary}

\begin{proof}
Unions of downsets are downsets and joins follow from the generators. An omitted pair supplies a countably infinite independent family by Theorem~\ref{res:6}, and $\Omega$ is countable. For the first intersection put $B=\operatorname{acl}(W_I)$ and take $x$ in the left side. Since $B(x)\subseteq F(I)$, if $x$ were transcendental over $B$, adjoining any finite list of outside witnesses to $B(x)$ would increase transcendence degree by the full length of that list by Theorem~\ref{res:6}. But $x$ is algebraic over $B$ with some such finite list adjoined, a contradiction. The reverse inclusion is immediate. Apply Lemma~\ref{res:5} to the independent family $W$ (Theorem~\ref{res:6} with empty downset) to obtain the second formula.
\end{proof}

Consequently every $x\in \operatorname{acl}(W)$ has a least allowed downset, generated by the labels of its finite support in $W$. Conversely every finitely generated downset occurs by summing one witness per maximal generator. These numbers need not be real for complex input data.

\Needspace{4\baselineskip}
\begin{corollary}[increasing restrictions]\label{res:8}
For each $\lambda$ choose any increasing sequence of downsets $I_{\lambda,n}$ within that class, starting with the empty set at zero. At infinity take their union. Replace $E(f)$ by $F(\bigcup_\lambda I_{\lambda,f(\lambda)})$. The intersection and join formulas of Theorem~\ref{res:2} still hold. Every element of the field at $f_\infty$ has a unique finite least profile for these restrictions. If every finite step is strict, order reflection and the jump sizes of Theorem~\ref{res:2} also hold, and each finite profile is realized by some complex number.
\end{corollary}

\begin{proof}
Within a class the fields are nested and at infinity their union is the field of the union by finite character. Choose successive basis increments as in Section~\ref{sec:3}, allowing empty increments. Lemma~\ref{res:4} still applies and Lemma~\ref{res:5} proves the formulas. Taking the largest level of the finite support in each class, with default zero, gives the least profile even when increments vanish. At a strict step Corollary~\ref{res:7} supplies the increment size. A sum using a newly admitted pair at each prescribed positive level realizes the profile by Theorem~\ref{res:6}, or by the support calculation above.
\end{proof}

\subsection{Intersections beyond chains}\label{sec:5.1}

\Needspace{4\baselineskip}
\begin{proposition}[lines]\label{res:9}
For any nonempty family of downsets $I_i$ consisting entirely of pairs with $\dim L=1$,
\[
 \bigcap_i F(I_i)=F\left(\bigcap_i I_i\right).
\]\end{proposition}

\begin{proof}
Every line label $\mathfrak a=(\lambda,L)$ is minimal. Choose $q\in\lambda$ and $\alpha\in K^\times$ with $|\alpha|<1$ and $[\alpha]_{\mathrm m}$ spanning $L$. Put $M_{\mathfrak a}=\mathbf M_{K,q,\alpha}$ as in \cite{AFlinear}, taking $K=\overline{\mathbb Q}$. Equality of two such lines means a rational proportionality of nonzero classes. Clearing denominators and killing torsion gives $\alpha^c=\beta^{c'}$ for nonzero integers $c,c'$, and the converse is immediate. For integer bases greater than one, multiplicative dependence likewise means having a common positive power. Thus representatives of one label give the same algebra by \cite[Theorem 1.1(a)]{AFlinear}, and representatives of distinct labels are inequivalent.

Apply Lemma~\ref{res:3} to any regular vector with this label. Its compressed system $H(z)=B(z)H(z^Q)$ has one variable and an equivalent pair $(Q,\beta)$. For each coordinate $g$,
\[
 H(z^Q)=B(z)^{-1}H(z),\qquad
 \sum_{j=0}^{m} a_j(z)g(z^{Q^j})=0
\]
for some $a_j\in K[z]$ not all zero. Indeed, the $m+1$ iterates belong to the $K(z)$-span of the $m$ entries of $H$, and we clear denominators. Thus $g\in K[[z]]$ satisfies \cite[(1.1)]{AFlinear}. Iterating forward to a convergence disk expresses the germ near $\beta$ by a finite product of matrices regular there times a convergent vector. Hence $\beta$ is not a pole. Since $M_{\mathfrak a}$ is a $K$-algebra, the recovery matrix over $K$ puts every original value coordinate in $M_{\mathfrak a}$.

Choose a maximal algebraically independent subset $T_{\mathfrak a}$ of these original generators. Then $F(\{\mathfrak a\})=\operatorname{acl}(T_{\mathfrak a})$. By \cite[Theorem 1.1(b)]{AFlinear} the algebras are linearly disjoint as a family. In a polynomial relation on finitely many labels, group terms by monomials in one label. Those monomials are linearly independent over $K$ and remain so over the algebra generated by the other labels. Each coefficient therefore vanishes. Induction on the number of labels proves independence of the indexed union. Consequently $F(I)=\operatorname{acl}(\bigcup_{\mathfrak a\in I}T_{\mathfrak a})$ for any set of lines, and Lemma~\ref{res:5} gives the identity.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[direct sums within base classes]\label{res:10}
Let $(\mathfrak a_s)_{s\in S}$ be a family of labels $\mathfrak a_s=(\lambda_s,L_s)$ such that, for each $\lambda$, the sum of the $L_s$ with $\lambda_s=\lambda$ is direct in $V$. Write $F_s=F({\downarrow}\mathfrak a_s)$, where ${\downarrow}\mathfrak a_s$ consists of the labels below or equal to $\mathfrak a_s$. For $R\subseteq S$ put
\[
 G(R)=\operatorname{acl}\left(\bigcup_{s\in R}F_s\right)
     =F\left(\bigcup_{s\in R}{\downarrow}\mathfrak a_s\right).
\]
Arbitrary transcendence bases $T_s$ of $F_s/K$ have algebraically independent indexed union. For every nonempty family of subsets $R_i\subseteq S$,
\[
 \bigcap_i G(R_i)=G\left(\bigcap_i R_i\right).
\]
In particular, two spaces in one class with $L_1\cap L_2=0$ give $F_1\cap F_2=K$.
\end{proposition}

\begin{proof}
Fix one class and take nonempty finite lists $X_s\subset T_s$ in finitely many of its blocks. One block requires no argument. For each block choose finitely many full regular value vectors over which $X_s$ is algebraic. Iterate all systems to a common base, which exists by taking a common multiple of the exponents on a fixed representative. In each block take the direct sum in separate variables and apply Lemma~\ref{res:3} to the concatenated input. Iterate the resulting systems to a common power $Q$ again. Advance the points along their $Q$-orbits into convergence domains. Iteration preserves regularity by the matrix product formula, compression and shifts recover the full vectors by invertible matrices over $K$, and the new tuples $\beta_s$ are multiplicatively independent within blocks with $L(\beta_s)\subseteq L_s$.

We check \cite[Theorem 2.6]{AF} for these blocks. With $h_s$ variables in block $s$, the transformation matrix is $\Theta_s=QI_{h_s}$. In the convention of \cite[Definitions 2.1--2.2]{AF} the system matrix is the inverse of ours, defined and invertible throughout the orbit. The germs have coefficients in $K$ and the points have nonzero algebraic coordinates of modulus less than one. Each $\Theta_s$ has nonnegative integer entries, is nonsingular, has sole eigenvalue $Q>1$ and has the positive all-ones eigenvector. Thus it belongs to the class of \cite[Definition 4.2]{AF}, and its iterates on the point tend to zero.

By directness, the coordinate classes of the concatenated tuple are independent over $\mathbb Q$. In particular, for any nonzero integer tuple $(\mu_s)_s$ and every $k\ge0$,
\[
 \prod_s ([Q^k]\beta_s)^{\mu_s}
 =\left(\prod_s\beta_s^{\mu_s}\right)^{Q^k}\ne 1.
\]
This also holds within each block. Hence each pair is admissible by \cite[Definition 4.4 and Theorem 4.6]{AF}. The spectral radii all equal $Q$ and the joint character condition holds even at individual iterates. Thus \cite[Corollary 2.9]{AF} under the hypotheses of \cite[Theorem 2.6]{AF} gives, for the resulting full vectors $Y_s$ of values,
\[
 \operatorname{trdeg}_K K((Y_s)_s)=\sum_s\operatorname{trdeg}_K K(Y_s).
\]

Adjoining $X_s$ to $K(Y_s)$ changes neither the corresponding degree nor the joint degree. Extend each $X_s$ to a transcendence basis of $K(Y_s,X_s)/K$. The concatenated list generates the joint field up to algebraicity and has length equal to its transcendence degree, so it is independent. Finite character gives the assertion within the class. Apply Lemma~\ref{res:4} to the independent unions in the different classes. Finally $G(R)=\operatorname{acl}(\bigcup_{s\in R}T_s)$, and Lemma~\ref{res:5} proves the formula, including $G(\varnothing)=K$.
\end{proof}

The principal downsets are pairwise disjoint. A common label would have to belong to the same class and have nonzero space in the intersection of two distinct summands. Thus for $I_i=\bigcup_{s\in R_i}{\downarrow}\mathfrak a_s$,
\[
 \bigcap_i I_i=\bigcup_{s\in\bigcap_i R_i}{\downarrow}\mathfrak a_s.
\]
This identifies the formula of Proposition~\ref{res:10} with the downset intersection identity.

\paragraph{Remark.} The lines of $2,3,6$ in one class have pairwise zero intersections but their sum is not direct, since $[6]_{\mathrm m}=[2]_{\mathrm m}+[3]_{\mathrm m}$. Proposition~\ref{res:9} still applies. Proposition~\ref{res:10} also permits higher-dimensional blocks, and places no directness condition across different base classes.

\paragraph{Open question.} Does $F(I)\cap F(J)=F(I\cap J)$ hold for arbitrary downsets? Proposition~\ref{res:10} applies to unions of principal downsets from a fixed direct-sum family. For general downsets, even knowing the intersections for all pairs of principal downsets would leave the intersections of their joins to be determined. Theorem~\ref{res:6} supplies independent witnesses outside each downset but does not construct simultaneous bases for all downsets. Corollary~\ref{res:7} only computes the trace on $\operatorname{acl}(W)$.

The least profiles here are existence statements and do not give an algorithm to recognize the profile of an arbitrary complex input.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra), including Codex, was used in developing and checking the arguments, reviewing related work, and drafting and revising this manuscript. This included the fixed-base reduction, the proof by derivations and the evaluation-subspace extension. Claude Opus 5.6 provided AI review of successive drafts and suggested the intersection results in Section~\ref{sec:5.1}, including the direct-sum extension, and recommended additional references.

\end{document}